\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}

\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\title{Exponential Exchange Defects and Linear Exchange Width in Highly Connected Binary Matroids}
\author{requirebuzz}
\date{}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\begin{document}
\maketitle
\begin{abstract}
We construct binary matroids with linear girth, cogirth, connectivity, and branch-width whose two-base exchange graphs have exponentially many components. In another family the same fiber also requires simultaneous exchanges of linear width. One construction transports a prescribed minor fiber into a degree with repetitions and omissions. A second realizes the obstruction in the all-ones degree, where two complementary bases partition the entire ground set. We describe all proper nonempty tight sets in the latter construction. These are high-connectivity realizations of exchange obstructions, not a new general refutation of White's conjecture.
\end{abstract}
\section{Statements and seeds}
In a two-base fiber of a matroid $M$, the ordered pairs of bases have a prescribed total multiplicity vector. A move of width at most $w$ exchanges at most $w$ elements in each direction, leaving the intersection fixed. The unordered version is the quotient by reversal. Write $\lambda_M(S)=r_M(S)+r_M(E\setminus S)-r(M)$, and use $\lambda+1$ for branch-width. A set is tight if its size equals twice its rank.
\begin{theorem}
For all sufficiently large integers $n$, there are binary matroids with the following properties, in each of two regimes:
\begin{enumerate}
\item On $158n$ elements and of rank $49n$, there is a two-base fiber in a degree with repetitions and omissions with exactly $2^n$ single-exchange components, ordered or unordered. Girth and cogirth exceed $5n$, and every cut has connectivity at least $\min\{|S|,|E\setminus S|,4n\}$.
\item On $178n$ elements and of rank $89n$, the all-ones fiber has at least $2^n$ single-exchange components in either version. Girth and cogirth exceed $5n$, and every cut has connectivity at least $\min\{|S|,|E\setminus S|,2n\}$.
\end{enumerate}
In each regime, for $n=3s$ another host with the same rank, size, and cut bounds has a single fiber with at least $2^{2s+1}$ single-exchange components which cannot be joined using moves of width less than $\lceil3s/2\rceil$. The branch-width bounds are respectively $4n+1$ and $2n+1$. In the second construction the proper nonempty tight sets are exactly $F_1\cup S$ with $S$ tight in the specified seed on $18n$ elements; the block $F_1$ has size $80n$.
\end{theorem}
If a fiber in a quadratic degree has $c$ unordered components, its defect modulo the symmetric single-exchange binomials has dimension $c-1$ over any coefficient field. Indeed exchange differences span the vectors with coordinate sum zero on each component; the full fiber kernel imposes a single zero-sum condition. Thus the respective defects in the first families are exactly and at least $2^n-1$.

We use the rank-nine binary matroid $L$ on 18 elements of Larson \cite{larson}. In its all-ones fiber Ercan \cite[Theorem 8.1]{ercan} gives two ordered components, of sizes 1728 and 3840, both invariant under reversal. Independent enumeration confirmed this: eliminate over $\mathbb F_2$ on all $\binom{18}{9}=48620$ subsets of Larson's displayed matrix (Example 1.4); 14848 are bases, of which 5568 have complementary bases. Join complementary pairs by swaps, testing both resulting subsets by the same rank test. Breadth-first search gives the two stated sizes and a reversal test preserves each. A separate exact verifier accompanies the manuscript. For any direct sum with prescribed fiber in each factor, every move projects to moves of its width or less, and each factor move lifts acting only in that factor. Consequently the component partition at every width is the product partition. Where factor classes are reversal-invariant, reversal does not identify two such classes.

For clarity we give the second seed explicitly; it is the cyclic construction in the companion \cite{comp}. For $\ell\ge3$ take independent coordinates $a_i,b_i,e_i$, with indices cyclic modulo $\ell$. Site $i$ has three legs $\{u,u+e_i\}$ with
\[
u=a_i,\quad b_i,\quad a_i+b_i+e_{i+1}.
\]
Its rank is $3\ell$: differences within legs give $e_i$ and the first two legs supply $a_i,b_i$. Each basis in a complementary pair must meet at least two legs at every site, to span both private coordinates. If a site has a double, single and empty leg, both rows have that pattern and both span $e_i$ locally. At any other site some row spans $e_{i+1}$ locally: for a $4$--$2$ split the four-element row has pattern $2,1,1$ since two doubles are dependent; it spans both $e_i$ and $e_{i+1}$. For a $3$--$3$ split of transversals, the sums in the two rows are $e_{i+1}+\epsilon_i e_i$ with opposite $\epsilon_i$. Thus a site of the second type cannot precede one of the first type, since a basis would span the same nonzero vector from disjoint subsets. All sites therefore have one type.

Both types occur. For the first choose opposite doubles in the first two legs in every site and split the third; each row spans $e_i$ locally and projects to independent private directions after this vector is eliminated. For the second choose complementary transversals with a nonconstant parity word. The residual vectors $e_{i+1}+\epsilon_i e_i$ are independent whenever some $\epsilon_i=0$, by propagation in a cyclic linear relation. This applies to both parity words. The two types are reversal-invariant, and changing type touches all $\ell$ sites, whereas a width-$w$ move touches at most $2w$. Denote this seed by $C_\ell$. Use $M=L^{\oplus n}$ for the first claim in each regime, or $M=C_{3s}\oplus L^{\oplus 2s}$ with $n=3s$ for the simultaneous claims. Both seeds have rank $9n$ and size $18n$.

\section{A prescribed minor and exact transfer}
We use the following elementary estimate throughout. For a uniform $p$ by $q$ binary matrix the probability of deficiency at least $j$ from $\min(p,q)$ is at most $4\cdot2^{-j^2}$. When $p\le q$, each $j$-subspace of the left kernel imposes $qj$ independent conditions, and there are at most $4\cdot2^{j(p-j)}$ such subspaces in the ambient space. The Gaussian binomial denominator is bounded below by $\prod_{i\ge1}(1-2^{-i})>1/4$: the first two factors give $3/8$ and the remaining product is at least $3/4$. Transpose if necessary. We also use $\sum_{j\le k}\binom{N}{j}\le(eN/k)^k$ for $1\le k\le N$, by bounding $(1+k/N)^N$ from below by $(k/N)^k$ times the sum.

In fact any binary seed of rank $r\le9n$ and size $m\le18n$ with full-row-rank matrix $A$ can be used here. Use column blocks $C,E,D$ of sizes $40n,m,100n$ and the random binary matrix
\[
\begin{pmatrix}I_{40n}&X&Y\\0&A&Z\end{pmatrix}
\]
with independent fair entries in $X,Y,Z$. Its rank is $R=40n+r$ and its column matroid $N$ satisfies $N/C\setminus D=M$ in every outcome. A coefficient vector supported only in $C$ cannot be a nonzero relation; otherwise its top image is uniform. The probability of a relation of weight at most $5n$ is less than $2^{-7n}$, using $(158e/5)^{5n}<2^{33n}$. A nonzero row functional produces $100n$ independent fair bits on $D$; the probability that some such functional has weight at most $5n$ on the full ground set is less than $2^{-22n}$, using $(100e/5)^{5n}<2^{29n}$ and at most $2^{49n}$ functionals. These events bound the girth and cogirth respectively.

For any fixed $S$ quotient the top projection by the coordinate columns from $C$ in $S$. The remaining top columns are uniform, giving $r_N(S)\ge\min(40n,|S|)-h$ outside a probability $4\cdot2^{-(h+1)^2}$, with $h=\lfloor n/2\rfloor$. If $S$ contains at least $50n$ columns of $D$, the corresponding full matrix is uniform and $r_N(S)\ge R-h$ with the same bound. Union over all sets incurs at most $8\cdot2^{158n-(h+1)^2}$. When both sides have size greater than $5n$, one contains at least half of $D$, giving $\lambda_N(S)\ge 5n-2h\ge4n$. Otherwise the smaller side is independent and its complement spans by the girth and cogirth bounds. All desired events occur simultaneously for sufficiently large $n$.

Give each column of $C$ multiplicity two and each column of $D$ zero, keeping the specified seed degree on $E$. Every basis in a pair must contain $C$ and avoid $D$, so adding $C$ to both bases gives a graph isomorphism at every width, also after reversal. This proves the exact component count for the first seed and the simultaneous bounds for the second seed.

\section{A host in the all-ones degree}
For a seed with $2r$ elements partitionable into two bases, let $T_t(M)$ be the matroid of
\[
\begin{pmatrix} I_t &Y&X\\0&0&A\end{pmatrix},\qquad Y\ \text{invertible},
\]
where the first two blocks form $F=C\sqcup D$. The set $F$ is tight and both $C,D$ are bases of its restriction. A complementary basis pair must allocate exactly $t$ elements of $F$ to each side. The basis tests for the resulting pairs in the restriction and the contraction are independent of one another by the displayed matrix. Thus the width-one ordered graph is the Cartesian product of the two fiber graphs. For width $w$ each move projects with width at most $w$, and individual factor moves lift, again giving the product component partition; compare the tight-set decomposition of \cite[Lemma 3.2]{bms} and \cite[Lemma 2.4(ii)]{ercan}. Complementing each basis identifies the dual all-ones fiber with the original by reversal and preserves widths. Therefore in
\[
U(M)=\bigl[T_{40n}\bigl((T_{40n}(M))^*\bigr)\bigr]^*
\]
the seed obstructions survive in the all-ones degree, in both versions. The intermediate rank and size are $49n,98n$; the final ones are $89n,178n$.

For the girth and cut bounds choose $Y,X$ initially with independent fair bits in both stages, imposing invertibility only by intersection with the success events. Each $Y$ is invertible with probability greater than $1/4$. In either stage a small relation must involve a column outside $C$, and its top image is uniform, giving failure at most $2^{-6n}$, since $(178e/5)^{5n}<2^{34n}$. The second input $P$ is the dual of the first output, so it already has cogirth greater than $5n$. Choose a row functional in the second stage, split as $(u,v)$ by rows. If $u=0$ and $v\ne0$, the old columns prevent small weight by that cogirth property. If $u\ne0$, the $138n$ coordinates outside $C$ are independent fair bits. The corresponding union bound is less than $2^{-17n}$, using $(138e/5)^{5n}<2^{32n}$ and at most $2^{89n}$ functionals.

For a cut choose either side $S$; write $c=|S\cap C|$, $d=|S\cap D|$, $f=c+d$, $e=|S\cap E(P)|$, $a=r_P(S\cap E(P))$. Eliminate the $c$ top coordinates and pivot on $a$ independent old bottom columns. Conditional on their top entries, the remaining $d+e-a$ top columns are independent uniform vectors in dimension $t-c$. Hence, with $h=\lfloor n/4\rfloor$, outside a common bad event of probability $4\cdot2^{178n-(h+1)^2}$, every side satisfies
\[
r_{T_t(P)}(S)\ge a+\min\{t,f+e-a\}-h.
\]
This follows by writing the rank bound first as $c+a+\min(t-c,d+e-a)-h$. Choose the side with at most $t$ points of $F$ as $S$, so the other side has at least $t$. Applying both rank bounds gives
\[
\lambda_{T_t(P)}(S)
 \ge \lambda_P(S\cap E(P))+\min\{t,f+e-a\}-2h.
\]
When the minimum is $t$ this is at least $t-2h$. Otherwise it is at least $f+r_{P^*}(S\cap E(P))-2h$, by the dual rank formula. Since $P^*$ is partitionable into two bases, that dual rank is at least $e/2$. If both sides have size greater than $5n$, this gives at least $2n$. If the smaller side has size at most $5n$, it is independent and its complement spans. Invertibility, girth, cogirth and the simultaneous cut bounds are compatible by the displayed probabilities. Duality preserves $\lambda$. In either construction a centroid of a subcubic branch tree has an incident edge with both leaf sets at least one third of the ground set, proving the asserted branch-width bounds.

\section{The precise tight sets}
The rank estimate in the preceding proof can be imposed in both stages, with the same $h$ and analogous negligible failure. In addition impose cogirth $>2h$ on the restriction $[I_t,Y]$. For a bad nonzero top row, both $u$ and $uY$ must have weight at most $2h$. The number of candidates for $u$ is at most $\sum_{j\le2h}\binom tj$ and $uY$ is uniform for each. Squaring the sum and multiplying by $2^{-t}$ gives $o(1)$ for $t=40n$, independent of the previous bad events.
For a nonempty tight set in a stage, $\lvert S\rvert>5n$ by girth, and
\[
0=2r_T(S)-|S|\ge \min\{|S|,2t-f+2a-e\}-2h .
\]
Here $2a-e\ge0$ because the old ground set splits into two bases. Consequently $F\setminus S$ has at most $2h$ elements. By the restriction cogirth, $F\cap S$ spans the top space; thus the rank is exactly $t+a$. Tightness now forces $f=2t$ and $2a=e$. The converse holds as well. Under duality a set is tight precisely when its complement was tight before duality, by $2r_{M^*}(E\setminus S)-|E\setminus S|=2r_M(S)-|S|$. Apply this rule between the two stages and again at the end. The proper nonempty tight sets are exactly $F_1\cup S$ for tight $S\subseteq E(M)$, with size between $80n$ and $98n$. Thus the construction does not establish that exchange obstructions survive without proper tight sets.

\paragraph{Scope.} The exchange obstructions in the seeds and the basic tight factorization through restriction and contraction are prior inputs; the contributions are the specified high-connectivity hosts, exact fiber transfer, all-ones realization, and tight-set classification. Compare the random-minor setting of \cite{ay}; the required minor is built in, rather than discovered in the random matroid. No assertion about optimal constants, deterministic constructions, or generation by arbitrary quadratic binomials follows here.

\noindent AI tools used: ChatGPT
\end{document}